\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}

\author{Ranbaixin}
\date{}
\title{The Maximum Logarithmic Dispersion of Divisors}
\begin{document}\maketitle
\begin{abstract}
Let \(F(x)\) be the maximum, over positive integers \(n\le x\), of the sum of squared deviations of the logarithms of divisors of \(n\) from \((\log n)/2\). If \(T(x)\) is the maximum divisor count in the same range, we prove \(F(x)\sim\tfrac14 T(x)\log x\log\log x\), as proposed by Patrick Nickerson. The proof controls near-record integers by exchanging sets of prime powers for unused primes. The limit is formalized in Lean.
\end{abstract}
\section{The proposed limit}
Let \(\tau(n)\) count positive divisors, and use natural logarithms. For real \(x\ge1\), put
\[
 D(n)=\sum_{d\mid n}(\log d-\tfrac12\log n)^2,\quad
 F(x)=\max_{1\le n\le x}D(n),\quad T(x)=\max_{1\le n\le x}\tau(n).
\]
The two maxima are taken independently over integers. Nickerson \cite{MO} proposed the limit below and gave a subsequence lower bound using superior highly composite numbers. An upper bound must account for integers that give up some divisors in exchange for more logarithmic spread.
\begin{theorem}
As real \(x\to\infty\), \(F(x)/(T(x)\log x\log\log x)\to1/4\).
\end{theorem}
If \(a_p\) is the exponent of \(p\mid n\), a uniformly chosen divisor of \(n\) has independent exponents uniform on \(\{0,\ldots,a_p\}\). Taking variances gives the pointwise identity (see \cite[Section 1]{DT} and \cite{MO})
\begin{equation}\label{variance}
 D(n)/\tau(n)=\tfrac1{12}\sum_{p\mid n}a_p(a_p+2)(\log p)^2.
\end{equation}
The empty sum covers \(n=1\).
\section{Exchanging prime powers}
Put \(L=\log x\), \(t=\log L\), \(c=\log 2\), \(y=Lt^2\), \(h=\log y\), \(z=L/t^4\), and \(g=\log z\). Work with sufficiently large \(x\), so \(h\sim g\sim t\). For \(n\le x\) put \(b_p=a_p\log p\), with \(\sum b_p\le L\). There are at least \(2L/c\) primes up to \(y\) for large \(x\), by the prime number theorem since \(y/\log y\sim Lt\). (The pinned Lean proof uses an elementary prime-pool bound.) At most \(L/c\) primes divide \(n\).

For any set \(S\) of prime divisors of \(n\), remove their full powers and insert \(k=\lfloor \sum_{p\in S}b_p/h\rfloor\) distinct unused primes at most \(y\). There are enough because \(k\le L/h\). The new integer is at most \(n\) because its inserted factors have log sum at most \(kh\). Its divisor count is
\(\tau(n)2^k/\prod_{p\in S}(a_p+1)\le T(x)\).
Taking logs, using the lower bound for the floor, and taking \(S\) to be precisely the indices with positive excess gives
\begin{equation}\label{exchange}
 \sum_{p\mid n} e_p\le h\left(1+\frac{\log(T(x)/\tau(n))}{c}\right),
 \qquad e_p=\max\{0,b_p-(h/c)\log(a_p+1)\}.
\end{equation}
The term involving \(T(x)/\tau(n)\) makes this estimate useful even below the divisor record.
\section{Matching bounds at all large thresholds}
If \(\tau(n)<T(x)/L\), the pointwise bound \(D(n)\le\tau(n)L^2/4\) gives \(D(n)<T(x)L/4\). Otherwise \eqref{exchange} gives \(\sum e_p\le B=h(1+t/c)\). Since \(a_p\le L/c\) and \(\log(1+L/c)\le2t\) for large \(x\), every \(b_p\le M=B+2ht/c=O(t^2)\).
\begin{itemize}
\item For \(p<z\) the total of \(b_p^2\) is at most \(zM^2=O(L)\).
\item For \(p\ge z,\ a_p=1\), one has \(e_p=(b_p-h)_+\), and \(b_p^2\le h b_p+M e_p\).
\item For \(p\ge z,\ a_p\ge2\), the inequality \((a_p+1)^2\le3^{a_p}\) follows by induction starting at 2. Choose \(0<\delta<1-\log 3/(2c)\). For large \(x\), \(h\log3/(2c)\le(1-\delta)g\). Since \(\log p\ge g\), this gives \(e_p\ge\delta b_p\) and \(b_p^2\le M e_p/\delta\).
\end{itemize}
It follows from \eqref{variance} and \(a_p(a_p+2)\le3a_p^2\) that
\[
 4D(n)/\tau(n)\le\sum_{p\mid n}b_p^2
 \le hL+zM^2+MB/\delta=(1+o(1))Lt.
\]
The errors are uniform since \(MB=O(t^4)\). Combining both divisor-count cases bounds \(F(x)\) from above.

For the lower bound, choose an integer \(m\le x\) with \(\tau(m)=T(x)\). Then \(2m>x\), since \(\tau(2m)>\tau(m)\), and \(\log m>L-c\). At most \(zM\) of \(\log m\) comes from primes below \(z\). For all remaining primes \(a_p(a_p+2)(\log p)^2\ge3g b_p\). Thus
\[
 F(x)\ge D(m)\ge\tfrac14 T(x)g(L-c-zM).
\]
As \(zM=O(L/t^2)\) and \(g\sim t\), this gives the limit for all large real thresholds.
\section*{Formalization, scope and AI disclosure}
The \href{https://github.com/Ranbaixin/palomar-mo-514484/tree/099f2a6063e5d4bc3f6e80e7141163e1b5e84364}{pinned Lean source}, registered in \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-19-000044\&version=1}{Palomar 000044, v1}, formalizes the limit in the theorem named
\texttt{maximal\_logarithmic\_divisor\_dispersion\_asymptotic} in \texttt{Solution.lean}. The real suprema in the statement express the two finite maxima. Classical results on highly composite numbers provide context \cite{AE}. We do not claim that both maxima occur at the same integer, settle the bibliographic questions in \cite{MO}, or claim priority.

OpenAI Codex assisted with the mathematics, Lean implementation, internal checks and exposition, as documented in the pinned project. An OpenAI assistant helped prepare this manuscript from those sources.

\end{document}